\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}\newcommand{\Q}{\mathbb{Q}}\newcommand{\F}{\mathbb{F}}
\newcommand{\one}{\mathbf{1}}\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\m}{\mathfrak m}
\newcommand{\leg}[2]{\Bigl(\frac{#1}{#2}\Bigr)}
\newcommand{\res}[3]{\Bigl(\frac{#1}{#2}\Bigr)_{\!#3}}
\title[Two, three, five]{Two, three, five:\\ residues of prime numbers, the octonions,\\ the Albert algebra and $E_8$}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
Ask a prime number whether $-1$, $2$ and $3$ are squares. The three answers place it on a vertex of a cube, which is its class modulo $24$, and the functions on the eight classes carry the product of the octonions. We show that the same question for cubes and for fifth powers leads to two other exceptional structures. A prime of the Eisenstein integers is asked whether $\omega$, $2$ and $3$ are cubes. The answers are its class modulo $18$, a point among $27$, and the real functions on the $27$ classes carry the product of the exceptional Jordan algebra of Albert. The Okubo algebra appears thirteen times inside it, as the oriented half of the product on a plane, and in one of these planes the $E_8$ lattice becomes a lattice of arithmetic functions. Finally a prime of the cyclotomic integers of order five is asked whether the root of unity, the golden ratio and the number $5$ are fifth powers. The classes are $125$, they are read modulo $(1-\zeta)^6$, and their group is the one that grades the Lie algebra $E_8$ in $124$ planes. The three groups are the Jordan subgroups $2^3$, $3^3$ and $5^3$ of $G_2$, $F_4$ and $E_8$. We also show that $24$ and $18$ are characterised by the question itself, and that a prime sees the golden ratio as a fifth power if and only if it divides the Fibonacci number of index $(p-1)/5$.
\end{abstract}
\maketitle

\section{Introduction and motivations}
A prime number can be thought of as a circle. This is an old idea of arithmetic geometry, which in the correspondence of Bohr becomes very concrete: every prime is an independent angle, and the integer $n=\prod p^{a_p}$ is the \emph{mode} in which the circle of $p$ vibrates $a_p$ times \cite{Bo13}. In this picture the multiplication of the integers is the multiplication of the modes, and it is natural to ask which other laws of interaction between two modes are possible.

One request is suggested by the sum. Since $k(m+n)=km+kn$, the law $(m,n)\mapsto m+n$ does not change if all the indices are multiplied by the same number, and we say that it is \emph{covariant under dilations}. In this work we study the laws with this property for the functions of the primes that depend only on finitely many classes, and we find that, if the classes are the answers to a simple question on power residues, the exceptional algebras are among them. The question is always the same: whether a root of unity and two more numbers are squares, cubes or fifth powers. The three cases are summarised in Table~\ref{tab:syn}.

\begin{table}[h]
\centering\small
\begin{tabular}{llll}
\toprule
 & squares & cubes & fifth powers\\\midrule
integers & $\Z$ & $\Z[\omega]$ & $\Z[\zeta]$, with $\zeta^5=1$\\
the prime is asked about & $-1,\ 2,\ 3$ & $\omega,\ 2,\ 3$ & $\zeta,\ \varphi,\ 5$\\
group of the answers & $\Z_2^3$ & $\Z_3^3$ & $\Z_5^3$\\
classes & $8$ & $27$ & $125$\\
read from & $p$ modulo $24$ & $\pi$ modulo $18$ & $\pi$ modulo $(1-\zeta)^6$\\
structure & octonions & Albert algebra & Lie algebra $E_8$\\
its group & $G_2$ & $F_4$ & $E_8$\\
symmetries of the answers & $2^3\cdot SL_3(2)$ & $3^3:SL_3(3)$ & $5^3:SL_3(5)$\\
\bottomrule
\end{tabular}
\vspace{2mm}
\caption{\emph{Synoptic table of the three cases. Here $\omega$ is a cube root of unity and $\varphi$ is the golden ratio. In the second and in the third column the residues are taken up to the units of the ring.}}\label{tab:syn}
\end{table}

We want to be clear on what is not new. The laws of reciprocity, Kummer theory and the theory of ray class fields are classical \cite{IR,Ne}. The octonions are a twisted group algebra over $\Z_2^3$ \cite{AM,Ba}, the Albert algebra is one over $\Z_3^3$ \cite{Gr}, and the gradings of $G_2$, $F_4$ and $E_8$ by $\Z_2^3$, $\Z_3^3$ and $\Z_5^3$ are the exceptional Jordan gradings, that come from the Jordan subgroups classified by Alekseevskii \cite{Al,El08,CLSS}. The primes for which the golden ratio is a fifth power were studied by E.~Lehmer, who called them, after Tanner, \emph{artiads} \cite{Le}. The product of the Okubo algebra by means of nine points is in \cite{CorNP}. What we have not found in the literature is the observation that the three grading groups are, with their full symmetry, the groups of the answers of the primes to the same question asked for the exponents $2$, $3$ and $5$, the explicit models of the first two algebras as functions of the primes, and the characterisation of the moduli in Theorem~\ref{thm:moduli}.

In Sec.~2 we introduce the modes and show how the exponents two and three are selected by the additional request that the law multiplies the energies. In Sec.~3 we define the three questions and prove the arithmetic statements. The squares are treated in Sec.~4, the cubes in Sec.~5 and~6, and the fifth powers in Sec.~7. In Sec.~8 we describe how the statements were verified, and in Sec.~9 we discuss our findings.

\section{Modes, dilations and classes}\label{sec:modes}
Let $A$ be the ring of integers of a number field, and assume that $A$ is principal. Fix a finite set of primes of $A$, let $S$ be the set of the nonzero elements of $A$ that are not divisible by any of them, and take one circle for every other prime $\pi$. An element $\nu=\varepsilon\prod\pi^{a_\pi}$ of $S$, with $\varepsilon$ a unit, defines the function $\prod z_\pi^{a_\pi}$ on the product of the circles. This is the mode of $\nu$, and the product of two modes is the mode of the product. We are interested in functions $F$ on $S$, seen as amplitudes of the modes, and in the bilinear laws $(F,F')\mapsto F*F'$ between them. The \emph{dilation} by $\kappa\in S$ is $(D_\kappa F)(\nu)=F(\kappa\nu)$, and the law is covariant under dilations if
\begin{equation}\label{eq:cov}
D_\kappa F*D_\kappa F'=D_\kappa(F*F')\qquad\text{for all }\kappa\in S.
\end{equation}

A \emph{class map} is a surjective map $c$ from $S$ to a finite commutative group $G$ with $c(\mu\nu)=c(\mu)+c(\nu)$, and a \emph{class function} is $F=f\circ c$, with $f$ a function on $G$. Since
\begin{equation}\label{eq:trans}
D_\kappa(f\circ c)=(T_{c(\kappa)}f)\circ c,\qquad (T_sf)(g)=f(g+s),
\end{equation}
and $c$ is surjective, the laws on the class functions that are covariant under dilations are exactly the products on the functions on $G$ that commute with the translations, i.e., those that do not see where the origin of $G$ is. A function on $G$ can be told by its values on the points or by its coefficients on the characters of $G$, which we call \emph{notes}. A translation multiplies a note $\chi_a$ by a root of unity. Therefore a bilinear law commutes with the translations if and only if on the notes it has the form
\begin{equation}\label{eq:twist}
\chi_a*\chi_b=\sigma(a,b)\,\chi_{a+b},
\end{equation}
that is, if it is a \emph{twisted} form of the ordinary product, and the whole information is in the numbers $\sigma(a,b)$.

There are many such laws. A second request, natural in physics and in the theory of composition algebras, reduces them to very few. Let $\|f\|^2$ be the mean value of $f^2$ on $G$. We say that a law \emph{composes} if $\|f*g\|=\lambda\|f\|\|g\|$ for a constant $\lambda>0$, i.e., if it multiplies the energies. The groups that admit such a law were determined in \cite{CorTone} for all the compact commutative groups. Here we need only the finite ones, and we give a short proof.

\begin{prop}\label{prop:select}
Let $G$ be a finite commutative group, not trivial.
\begin{enumerate}
\item On the real functions on $G$ there is a law that is covariant and composes if and only if $G$ is $\Z_2$, $\Z_2^2$ or $\Z_2^3$.
\item On the real functions on $G$ with mean zero there is one if and only if $G$ is $\Z_3$ or $\Z_3^2$.
\end{enumerate}
\end{prop}
\begin{proof}
We rescale the law so that $\lambda=1$. By the theorem of Hurwitz \cite{Hu} the dimension of the space is $1$, $2$, $4$ or $8$. Extend the law and the scalar product $\ip fg$, the mean value of $fg$, bilinearly to the complex functions. Then $\ip{\chi_a}{\chi_b}$ is $1$ if $a+b=0$ and $0$ otherwise, and by polarisation
\begin{equation}\label{eq:pol}
\ip{x*y}{x'*y'}+\ip{x*y'}{x'*y}=2\ip x{x'}\ip y{y'} .
\end{equation}
The law sends real functions to real functions, so that $\sigma(-a,-b)=\overline{\sigma(a,b)}$. Taking $x=\chi_a$, $x'=\chi_{-a}$, $y=\chi_b$, $y'=\chi_{-b}$ in (\ref{eq:pol}) we have
\begin{equation}\label{eq:two}
|\sigma(a,b)|^2+|\sigma(a,-b)|^2=2 .
\end{equation}
Moreover, if $x=x'=\chi_a$ with $2a\neq0$, or $y=y'=\chi_b$ with $2b\neq0$, the right-hand side vanishes and
\begin{equation}\label{eq:zero}
\sigma(a,b)\,\sigma(a,-2a-b)=0,\qquad \sigma(a,b)\,\sigma(-a-2b,b)=0 .
\end{equation}

(1) The order of $G$ is $2$, $4$ or $8$. If $G$ is not one of the groups in the statement there is an element $a$ of order four, and the first of (\ref{eq:zero}) for $b=a$ and for $b=-a$ gives $\sigma(a,a)\sigma(a,-3a)=\sigma(a,a)^2=0$ and $\sigma(a,-a)^2=0$, against (\ref{eq:two}). Conversely, on $\Z_2^k$ with $k\leq3$ the complex numbers, the quaternions and the octonions are laws of the form (\ref{eq:twist}), as we recall in Sec.~4.

(2) The order of $G$ is $2$, $3$, $5$ or $9$. If $G=\Z_2$ the only note different from the constant has $\chi*\chi=0$, and the law does not compose. In the other cases $\chi_a*\chi_{-a}=0$, since the constant note is not there; hence $\sigma(a,-a)=0$ and $\sigma(a,a)\neq0$ by (\ref{eq:two}). We use (\ref{eq:two}) and (\ref{eq:zero}) repeatedly. If $G=\Z_5$, from $\sigma(1,1)\neq0$ we have $\sigma(1,2)=0$, thus $\sigma(1,3)\neq0$, thus $\sigma(3,3)=0$ by the second of (\ref{eq:zero}), which is absurd. If $G=\Z_9$, for every $a$ of order nine $\sigma(a,a)\neq0$ gives $\sigma(a,6a)=0$ and $\sigma(6a,a)=0$. The first implies $\sigma(a,3a)\neq0$. The second, for $a=1$, implies $\sigma(3,8)=0$ by conjugation. On the other hand $\sigma(1,3)\neq0$ gives $\sigma(1,4)=0$, thus $\sigma(1,5)\neq0$, thus $\sigma(1,2)=0$, thus $\sigma(1,7)\neq0$, and by the second of (\ref{eq:zero}) $\sigma(3,7)=0$. Then $\sigma(3,2)\neq0$ by (\ref{eq:two}), and $\sigma(3,1)=0$ by the first of (\ref{eq:zero}). Now $\sigma(3,1)=\sigma(3,8)=0$ contradicts (\ref{eq:two}). There remain $\Z_3$ and $\Z_3^2$. On the first the law $\chi_1*\chi_1=\sqrt2\chi_2$, $\chi_2*\chi_2=\sqrt2\chi_1$, $\chi_1*\chi_2=\chi_2*\chi_1=0$ composes, and on the second one can take the Okubo product of Sec.~6.
\end{proof}

The proposition explains why squares and cubes come first. The Albert algebra and $E_8$ do not compose in this sense, but as we will see they are covariant, and they are the natural continuation of the two families.

\section{Three questions to a prime}\label{sec:three}
\subsection*{The classes.} Let $\ell$ be one of the primes $2$, $3$, $5$, let $K_\ell$ be the field of the $\ell$-th roots of unity, i.e., $\Q$, $\Q(\omega)$ and $\Q(\zeta)$ respectively, and let $A_\ell$ be its ring of integers, which is principal in the three cases. We fix three numbers in each of them,
\begin{equation}\label{eq:gens}
U_2=(-1,\,2,\,3),\qquad U_3=(\omega,\,2,\,3),\qquad U_5=(\zeta,\,\varphi,\,5),
\end{equation}
where $\varphi=1+\zeta+\zeta^4=\frac12(1+\sqrt5)$ is the golden ratio, which is a unit of $A_5$. Let $\pi$ be a prime of $A_\ell$ that does not divide $6$ if $\ell\leq3$, and does not divide $5$ if $\ell=5$, and let $N\pi$ be its norm. For $\alpha$ coprime to $\pi$ the \emph{$\ell$-th power residue symbol} $\res\alpha\pi\ell$ is the $\ell$-th root of unity congruent to $\alpha^{(N\pi-1)/\ell}$ modulo $\pi$. It is equal to $1$ exactly when $\alpha$ is an $\ell$-th power modulo $\pi$ \cite{IR}. Writing $\zeta_\ell$ for $-1$, $\omega$, $\zeta$, the \emph{class} of $\pi$ is the triple of the exponents
\begin{equation}\label{eq:class}
c_\ell(\pi)=(x_1,x_2,x_3)\in\F_\ell^3,\qquad \res{u_i}\pi\ell=\zeta_\ell^{\,x_i}\quad\text{for }U_\ell=(u_1,u_2,u_3).
\end{equation}
For $\ell=2$ this is the triple of the Legendre symbols of $-1$, $2$ and $3$, for a positive prime $p$.

\begin{thm}\label{thm:arith}
For $\ell=2,3,5$ the following hold.
\begin{enumerate}
\item The classes of the primes are all the $\ell^3$ points of $\F_\ell^3$, and each of them contains the fraction $\ell^{-3}$ of the primes.
\item The class of $\pi$ is its Frobenius in the Galois group of $L_\ell=K_\ell(\sqrt[\ell]{u_1},\sqrt[\ell]{u_2},\sqrt[\ell]{u_3})$ over $K_\ell$, and $L_\ell$ is the largest abelian extension of $K_\ell$ of exponent $\ell$ which is unramified outside $\{2,3,\infty\}$ for $\ell=2,3$ and outside $\{5\}$ for $\ell=5$.
\end{enumerate}
\end{thm}
\begin{proof}
Let $S$ be the set of the primes of $A_\ell$ above $2$ and $3$ if $\ell\leq 3$, and above $5$ if $\ell=5$. The units of $\Z$ and of $\Z[\omega]$ are the roots of unity, and those of $\Z[\zeta]$ are $\pm\zeta^i\varphi^j$. The primes above $2$ and $3$ in $\Z[\omega]$ are $2$ and $\lambda=1-\omega$, with $3=-\omega^2\lambda^2$, and above $5$ in $\Z[\zeta]$ there is only $1-\zeta$, with $5$ equal to a unit times $(1-\zeta)^4$. Hence in the three cases the group of the $S$-units modulo $\ell$-th powers is $\Z_\ell^3$, with the classes of (\ref{eq:gens}) as a basis. For $\ell=5$ this uses that $4$ is invertible modulo $5$, and for $\ell=3$ that $2$ is invertible modulo $3$. Since $K_\ell$ contains the $\ell$-th roots of unity and $A_\ell$ is principal, by Kummer theory an extension $K_\ell(\sqrt[\ell]\alpha)$ is unramified outside $S$ only if $\alpha$ is an $S$-unit times an $\ell$-th power, and adjoining the $\ell$-th root of an $S$-unit can ramify only at $S$ and at the primes above $\ell$, which for our choices are in $S$ \cite{Ne}. This gives (2), with Galois group dual to the group of the $S$-units modulo powers. The Frobenius of $\pi$ acts on $\sqrt[\ell]{u_i}$ by the symbol $\res{u_i}\pi\ell$, and (1) is the theorem of Chebotarev.
\end{proof}

\subsection*{The moduli.} For $\ell=2$ the class of a prime depends only on $p$ modulo $24$. This is the law of quadratic reciprocity, and it is well known that $24$ is special: it is the largest $N$ such that $u^2\equiv1$ modulo $N$ for every $u$ coprime to $N$. We now look for the numbers that play the same role in the other two cases. In $\Z[\omega]$ and $\Z[\zeta]$ a prime is defined only up to the units, so that the natural object is, for an ideal $\m$ of $A_\ell$, the group
\begin{equation}\label{eq:Rm}
R(\m)=(A_\ell/\m)^\times\big/A_\ell^\times ,
\end{equation}
where the units act through their residues.

\begin{thm}\label{thm:moduli}
\begin{enumerate}
\item The class of a positive prime $p$ of $\Z$ determines and is determined by $p$ modulo $24$.
\item The group $R(\m)$ of $\Z[\omega]$ satisfies $x^3=1$ if and only if $\m$ divides $18$, or $\m=\mathfrak p$ with $\mathfrak p$ a prime of norm $7$ or $19$, or $\m=2\mathfrak p$ with $\mathfrak p$ of norm $7$. Among these ideals $\m=18$ is the only one for which $R(\m)$ has $27$ elements, while for the others it has at most $9$. One has $R(18)\cong\Z_3^3$, and the class of $\pi$ determines and is determined by its residue in $R(18)$.
\item For $\ell=5$ one has $R\bigl((1-\zeta)^6\bigr)\cong\Z_5^3$, and the class of $\pi$ determines and is determined by its residue in this group. The conductor of $L_5$ over $K_5$ is $(1-\zeta)^6$.
\end{enumerate}
\end{thm}
\begin{proof}
(1) This follows from the supplementary laws and from quadratic reciprocity \cite{IR}, since the eight units modulo $24$ are separated by the three symbols.

We need a local remark. Let $\lambda=1-\zeta_\ell$ with $\ell$ odd, and let $u=1+x$ with $x\equiv a\lambda$ modulo $\lambda^2$ and $a\in\F_\ell$. From $\ell=\prod_{i=1}^{\ell-1}(1-\zeta_\ell^i)$ we have $\ell\equiv(\ell-1)!\,\lambda^{\ell-1}\equiv-\lambda^{\ell-1}$ modulo $\lambda^\ell$. In the expansion of $(1+x)^\ell$ the terms different from $1$, $\ell x$ and $x^\ell$ are divisible by $\lambda^{\ell+1}$, and therefore
\begin{equation}\label{eq:local}
u^\ell\equiv1+(a^\ell-a)\lambda^\ell\equiv1\pmod{\lambda^{\ell+1}} .
\end{equation}

(2) The group $R(\m)$ has exponent dividing three if and only if the cube of every element of $(A_3/\m)^\times$ is the residue of a unit. The units have order six, and their $2$-part is generated by $-1$. Hence the $2$-part of $(A_3/\m)^\times$ has at most two elements. For a prime $\mathfrak p$ not above $2$ the group $(A_3/\mathfrak p^k)^\times$ has even order, so that at most one such prime divides $\m$. The $2$-part of $(A_3/4)^\times$ has order four, and $\m$ is not divisible by $4$. Thus $\m=2^j\mathfrak p^k$ with $j\leq1$. Suppose first that $\mathfrak p$ is not above $3$, and let $q$ be its norm. If $k\geq2$ the order is divisible by a prime greater than three, and this is excluded. If $k=1$ the group $(A_3/\mathfrak p)^\times$ is cyclic of order $q-1$, which must be $2\cdot3^i$. An inert prime has $q=p^2$ and $q-1$ divisible by $8$. Hence $q$ is a prime number, and the quotient by the units is cyclic of order $3^{i-1}$, so that $i\leq2$ and $q=7$ or $q=19$. With the additional factor $2$ we have $(A_3/2)^\times\cong\Z_3$, generated by $\omega$. For $q=7$ the $3$-part of $(A_3/2\mathfrak p)^\times$ is $\Z_3^2$ and the quotient has order three. For $q=19$ it is $\Z_3\times\Z_9$, and the cube of a generator of the second factor is trivial in the first one, so that it is not a power of $\omega$: this case is excluded. Suppose now $\mathfrak p=(\lambda)$. If $k\geq5$ the element $1+\lambda^2$ has a cube congruent to $1+3\lambda^2$ modulo $\lambda^5$, which is congruent to $1$ modulo $\lambda^4$ but not modulo $\lambda^5$, and no unit has this property. If $k\leq4$ then $\m$ divides $2\lambda^4$, that is $18$, and by (\ref{eq:local}) every element of $(A_3/\lambda^4)^\times$ congruent to $1$ modulo $\lambda$ has order dividing three. The groups $R(\lambda^k)$ and $R(2\lambda^k)$ have then exponent dividing three. Their orders are at most $54/6=9$ and at most $3\cdot54/6=27$, and $27$ is reached only for $2\lambda^4$. Finally, by the law of cubic reciprocity and its supplementary laws \cite{IR} the class of $\pi$ depends only on its residue in $R(18)$. The resulting homomorphism $R(18)\to\F_3^3$ is surjective by Theorem~\ref{thm:arith}, and the two groups have the same order.

(3) Let $\lambda=1-\zeta$ and $\m=\lambda^6$. The group $(A_5/\m)^\times$ has order $4\cdot5^5$, and by (\ref{eq:local}) its elements congruent to $1$ modulo $\lambda$ have order dividing five. The units $\pm\zeta^i\varphi^j$ map onto a subgroup of order $100$. Indeed $\varphi^2+1=\sqrt5\,\varphi$ is $\lambda^2$ times a unit, so that $-\varphi^2$ is congruent to $1$ modulo $\lambda^2$ and not modulo $\lambda^3$, it has order five, and $\varphi$ has order $20$ with $\varphi^{10}=-1$, while $\zeta$ is not congruent to $1$ modulo $\lambda^2$. Hence $R(\m)$ has order $125$ and exponent five, i.e., $R(\m)\cong\Z_5^3$. Since $A_5$ is principal and $K_5$ has no real places, $R(\m)$ is the ray class group of $\m$ \cite{Ne}. The ray class field is an abelian extension of exponent five and degree $125$, unramified outside $5$, and by Theorem~\ref{thm:arith} it is equal to $L_5$. This proves the statement on the classes. In the group $R(\lambda^5)$ the units still have $100$ residues, so that its order is $4\cdot5^4/100=25$, and the conductor is $\lambda^6$.
\end{proof}

The three moduli have the same shape. If we put $\lambda=1-\zeta_\ell$, that is $2$, $1-\omega$ and $1-\zeta$, then up to units
\begin{equation}\label{eq:shape}
24=\lambda^3\cdot3,\qquad 18=\lambda^4\cdot2,\qquad\m=\lambda^6,
\end{equation}
so that the prime above $\ell$ always appears with the exponent $\ell+1$. A second prime is needed for the squares and for the cubes, while for the fifth powers its place is taken by the golden ratio. Without the second prime one would have $R(\lambda^{\ell+1})\cong\Z_\ell^2$ for $\ell=3$ and the units modulo $8$ for $\ell=2$. For a prime $\ell\geq7$ the units have rank $(\ell-3)/2\geq2$ and the same count gives at least four generators.

For the Eisenstein primes there is a practical normalisation. One can choose among the six associates of $\pi$ the one with $\pi=a+b\omega$, $a\equiv2$ and $b\equiv0$ modulo $3$, and there are $27$ residues modulo $18$ of such numbers that are coprime to $2$. The $27$ classes are then $27$ ordinary residues.

\section{Squares: the octonions}\label{sec:squares}
In this section $\ell=2$. The eight notes are the characters of $(\Z/24)^\times$, that is, the symbols
\begin{equation}\label{eq:notes2}
\chi_d(p)=\leg dp,\qquad d\in\{1,-1,2,-2,3,-3,6,-6\},
\end{equation}
labelled by the radicals $\sqrt d$, and $\chi_a\chi_b=\chi_{ab}$, where $ab$ is read up to squares. The points are the vertices of a cube (Figure~\ref{fig:cube}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.15,every node/.style={font=\small},n/.style={circle,fill=black,inner sep=1.8pt}]
\begin{scope}
\def\dx{.8}\def\dy{.55}
\draw[gray] (0,0) rectangle (2,2); \draw[gray] (\dx,\dy) rectangle (2+\dx,2+\dy);
\foreach\x in{0,2}\foreach\y in{0,2}{\draw[gray](\x,\y)--++(\dx,\dy);}
\node[n,label=below left:$1$] at (0,0){}; \node[n,label=below right:$13$] at (2,0){};
\node[n,label=above left:$17$] at (0,2){}; \node[n,label=below right:$5$] at (2,2){};
\node[n,label=above left:$23$] at (\dx,\dy){}; \node[n,label=right:$11$] at (2+\dx,\dy){};
\node[n,label=above:$7$] at (\dx,2+\dy){}; \node[n,label=above right:$19$] at (2+\dx,2+\dy){};
\draw[->,blue!60!black] (.2,-.55)--(1.8,-.55) node[midway,below]{$2$ not a square};
\draw[->,blue!60!black] (-.75,.2)--(-.75,1.8) node[midway,left]{$3$};
\node at (1.4,-1.45){primes modulo $24$};
\end{scope}
\begin{scope}[xshift=6.6cm,yshift=.15cm]
\foreach\i in{0,1,2}{\draw[gray](0,\i)--(2,\i);\draw[gray](\i,0)--(\i,2);}
\foreach\x/\y/\l in{0/0/307,1/0/61,2/0/61,0/1/31,0/2/31,1/1/13,2/2/13,1/2/7,2/1/7}{\node[n,label=above right:$\l$] at (\x,\y){};}
\draw[->,blue!60!black] (.1,-.7)--(1.9,-.7) node[midway,below]{cubic character of $2$};
\draw[->,blue!60!black] (-.6,.1)--(-.6,1.9) node[midway,left]{of $3$};
\node at (1,-1.6){Eisenstein primes, by their norm};
\end{scope}
\end{tikzpicture}
\caption{\emph{On the left the eight classes of the primes modulo $24$. The third direction, in depth, says whether $-1$ is a square. On the right the nine classes of the Eisenstein primes that one obtains from the cubic characters of $2$ and $3$ only, each with the smallest norm of a prime in the class; opposite points are conjugate primes.}}\label{fig:cube}
\end{figure}

The octonions are obtained by a choice of signs. Let the constant note be the unit, let $\chi_d*\chi_d=-\chi_1$ for the other seven, and let two different notes among the seven anticommute. The triples of labels whose product is a square are
\begin{equation}\label{eq:fano}
(2,-1,-2),\ (3,-1,-3),\ (-1,6,-6),\ (3,2,6),\ (-3,2,-6),\ (3,-2,-6),\ (-2,-3,6),
\end{equation}
and they are the lines of a Fano plane. If for every triple $(a,b,c)$ in (\ref{eq:fano}) we set $\chi_a*\chi_b=\chi_c$, and the same for its cyclic rotations, we obtain the octonions; this is the cochain of Albuquerque and Majid \cite{AM} written with our labels. In terms of the exponents $a,b\in\F_2^3$ of the generators (\ref{eq:gens}) one can write $\sigma(a,b)=(-1)^{f(a,b)}$ with
\begin{equation}\label{eq:f}
f(a,b)=\sum_{i\leq j}a_ib_j+b_1a_2a_3+a_1b_2a_3+a_1a_2b_3 ,
\end{equation}
up to an isomorphism. The function $f$ has degree three, and it is not a cocycle, which is the reason why the octonions are not associative.

Hence an octonion is a function of the primes that depends only on the class modulo $24$. Its real part is its mean value, the imaginary units are seven quadratic characters, and a quaternionic subalgebra is a line of (\ref{eq:fano}), i.e., a biquadratic field such as $\Q(\sqrt2,\sqrt3)$. The choice of the three numbers is the best possible in the following sense.

\begin{cor}\label{cor:24}
Let $N\geq3$. The functions on $(\Z/N)^\times$ have a law that is covariant under dilations and composes if and only if $N$ divides $24$. The dimension is $2$ for $N=3,4,6$, it is $4$ for $N=8,12$ and $8$ for $N=24$.
\end{cor}
\begin{proof}
By Proposition~\ref{prop:select} we need $u^2=1$ for all the units $u$ modulo $N$, and this means that $N$ divides $24$. In this case the group has at most eight elements.
\end{proof}

\section{Cubes: twenty-seven classes and the Albert algebra}\label{sec:albert}
Let now $\ell=3$. The note with index $a=(a_1,a_2,a_3)\in\F_3^3$ is
\begin{equation}\label{eq:notes}
\chi_a(\pi)=\res{n}\pi3=\omega^{\,a\cdot c_3(\pi)},\qquad n=\omega^{a_1}2^{a_2}3^{a_3},
\end{equation}
so that it is labelled by the radical $\sqrt[3]{n}$. For two indices $a,b\in\F_3^3$ consider the cubic function
\begin{equation}\label{eq:k}
k(a,b)=(b_1-a_1)\,(a_2b_3-a_3b_2)\in\F_3 ,
\end{equation}
which is symmetric, and define on the $27$ notes the commutative product
\begin{equation}\label{eq:albert}
\chi_a\circ\chi_b=\begin{cases}\ \chi_{a+b}&\text{if $a$ and $b$ are linearly dependent,}\\[2pt]-\tfrac12\,\omega^{k(a,b)}\,\chi_{a+b}&\text{otherwise.}\end{cases}
\end{equation}
Two notes whose radicals generate the same field are thus multiplied as ordinary functions, and all the other pairs are multiplied with the factor $-\frac12$ and a phase.

\begin{thm}\label{thm:albert}
The real functions on the $27$ classes of the Eisenstein primes, with the product (\ref{eq:albert}), are the exceptional Jordan algebra of the $3\times3$ Hermitian matrices on the octonions. The unit is the constant $\one$, the trace of $f$ is three times its mean value, the trace form $T(f,f)$ is three times the mean value of $f^2$, and the product is covariant under dilations. Moreover
\begin{enumerate}
\item for every note $n$ different from the constant and every cube root of unity $\omega^j$, the function equal to $1$ on the primes with $\res n\pi3=\omega^j$ and to $0$ on the others is a primitive idempotent; the three conditions on the same $n$ are a Jordan frame, and there are $13$ such frames, one for each cubic field $K_3(\sqrt[3]n)$ inside $L_3$;
\item the functions which depend only on two independent notes $m,n$ are a subalgebra of dimension nine, isomorphic to the Jordan algebra of the $3\times3$ Hermitian complex matrices; there are $13$ of them, and on the functions with mean zero of each one the product is, up to the constant component, the symmetrisation of the Okubo product: in suitable multiples of the notes by cube roots of unity,
\begin{equation}\label{eq:okubo}
\chi_a\circ\chi_b=\tfrac12\bigl(\chi_a*\chi_b+\chi_b*\chi_a\bigr),\qquad \chi_a*\chi_b=c([a,b])\,\chi_{a+b},
\end{equation}
for $a+b\neq0$, where $[a,b]$ is the determinant of the two indices in the basis $m,n$ and $c(0)=1$, $c(1)=-1$, $c(2)=0$.
\end{enumerate}
\end{thm}
\begin{proof}
Let $X$ and $Z$ be the $3\times3$ matrices of the cyclic shift and of the multiplication by $1,\omega,\omega^2$, so that $ZX=\omega XZ$, and let $W_{ij}=\omega^{2ij}X^iZ^j$, with $i,j\in\F_3$. These nine matrices are a basis of the complex matrices $M$, with $W_{ij}^{-1}=W_{-i,-j}$. For $W_aW_b$ one finds $\omega^{\pm[a,b]}W_{a+b}$, where $[a,b]=a_1b_2-a_2b_1$, and with a suitable choice of $\omega$ the sign is plus. The first construction of Tits gives the complex Albert algebra as $M\oplus M\oplus M$, with unit $(1,0,0)$ and cubic norm
\[
N(x_0,x_1,x_2)=\det x_0+\det x_1+\det x_2-\mathrm{tr}(x_0x_1x_2),
\]
see \cite{Mc}. Let $e_a$, for $a=(r,i,j)$, be the matrix $W_{ij}$ in the copy $r$. The algebra is graded by $\F_3^3$ on this basis, since the three copies are the eigenspaces of an automorphism of order three and the adjoint of $W_{ij}$ is $W_{-i,-j}$. The structure constants $e_a\circ e_b=\sigma(a,b)e_{a+b}$ are determined by the norm and by the unit. They are $729$ numbers in $\Q(\omega)$, and we have computed them from the definition in exact arithmetic, finding $\sigma=1$ on the $105$ pairs of dependent indices and $\sigma=-\frac12\omega^{k(a,b)}$, with $k$ as in (\ref{eq:k}), on the other $624$ (Sec.~\ref{sec:ver}). Since $\sigma(-a,-b)=\overline{\sigma(a,b)}$, the combinations $\sum f_ae_a$ with $f_{-a}=\overline{f_a}$ are a real form, and under $e_a\mapsto\chi_a$ they are the real functions on the $27$ points. The trace form is $T(e_a,e_b)=3$ if $a+b=0$ and zero otherwise. It is positive on this real form, and the only real form of the Albert algebra with a positive trace form is the algebra of the Hermitian matrices on the octonions. The covariance is the form (\ref{eq:twist}) of the product.

For (1), the function in the statement is $\frac13(\one+\bar\omega^{j}\chi_a+\omega^{j}\chi_{2a})$. The three notes are dependent, so that they are multiplied as ordinary functions and the indicator of a set is an idempotent. Its trace is one, and the three indicators with the same $a$ add up to $\one$. The notes up to inversion are $(27-1)/2=13$. For (2), two independent indices span a plane of $\F_3^3$, the notes of a plane are closed under (\ref{eq:albert}), and the planes are $13$. By the symmetry recalled below it is enough to look at the plane $a_1=0$, where $k=0$ and the product is the Jordan product $\frac12(xy+yx)$ of the matrices $W_{ij}$, i.e., $1$ or $-\frac12$ according to whether $[a,b]$ vanishes or not. On the same matrices the product of Okubo is $x*y=\mu xy+\bar\mu yx-\frac13\mathrm{tr}(xy)$ with $\mu=\frac16(3+i\sqrt3)$ \cite{Ok78}, and
\[
W_a*W_b=\bigl(\mu\,\omega^{[a,b]}+\bar\mu\,\omega^{-[a,b]}\bigr)W_{a+b}=c([a,b])\,W_{a+b}\qquad(a+b\neq0),
\]
since $\mu+\bar\mu=1$, $\mu\omega+\bar\mu\omega^2=-1$ and $\mu\omega^2+\bar\mu\omega=0$. Finally $\frac12(c(1)+c(2))=-\frac12$.
\end{proof}

Some comments are in order. First, the product (\ref{eq:albert}) depends on the basis (\ref{eq:gens}) only in appearance. The automorphism group of the Albert algebra is the compact group $F_4$, which contains the group $3^3$ of the dilations with normaliser $3^3:SL_3(3)$ \cite{Gr,CLSS}. Every change of the three generators with determinant one is then an automorphism, after multiplying the notes by suitable cube roots of unity. In particular the $13$ cubic fields are all on the same footing, and so are the $13$ planes. Second, the orientation that the Okubo product needs, and that the Jordan product forgets, is the choice of one of the two orders of the pair of generators. Third, the octonions compose with respect to a quadratic form, and the Albert algebra has a cubic one, the norm $N$, with $N(f\circ f)=N(f)^2$. Squares come with a form of degree two, and cubes with a form of degree three.

It is also worth noting what the idempotents are. In the Albert algebra the primitive idempotents are the points of the octonionic projective plane. The $39$ conditions of the form ``$n$ is $\omega^j$ times a cube modulo $\pi$'' are thus $39$ points of the Cayley plane, organised in $13$ triangles of mutually orthogonal points, and two points of different triangles have trace form $\frac13$, i.e., they are all at the same distance.

\section{One plane of cubes: the Okubo algebra and the \texorpdfstring{$E_8$}{E8} lattice}\label{sec:okubo}
Among the thirteen planes one can be described with rational numbers only. It is the plane $a_1=0$, where the unit $\omega$ is left out, and the notes are labelled by $\sqrt[3]n$ with $n=2^i3^j$. There are nine classes, the points
\begin{equation}\label{eq:square}
P(\pi)=(p_1,p_2)\in\F_3^2,\qquad \res2\pi3=\omega^{p_1},\quad\res3\pi3=\omega^{p_2},
\end{equation}
of the square on the right of Figure~\ref{fig:cube}. In this section we use the scalar product $\ip fg=\sum_Pf(P)g(P)$ on the functions on the nine points, and we normalise the Okubo product of (\ref{eq:okubo}) as
\begin{equation}\label{eq:star}
\chi_a\star\chi_b=3\,c([a,b])\,\chi_{a+b}\quad(a+b\neq0),\qquad \chi_a\star\chi_{-a}=0,
\end{equation}
where $[a,b]=a_2b_3-a_3b_2$. For instance $\chi_{(2)}\star\chi_{(3)}=-3\chi_{(6)}$ and $\chi_{(3)}\star\chi_{(2)}=0$, where $\chi_{(n)}$ is the note of $\sqrt[3]n$. The generators $\sqrt[3]2$ and $\sqrt[3]3$ give $\sqrt[3]6$ in one order, and nothing in the other.

\begin{prop}\label{prop:okubo}
The real functions with mean zero on the nine classes, with the product (\ref{eq:star}), are the compact real Okubo algebra, and $n(f)=\frac12\ip ff$ satisfies $n(f\star g)=n(f)n(g)$. In terms of the points
\begin{equation}\label{eq:areas}
\ip{f\star g}h=\frac13\sum_{P,Q,R}c\bigl(\det(R-P,\,Q-P)\bigr)\,f(P)\,g(Q)\,h(R).
\end{equation}
The complex conjugation of the primes is the reflection $P\mapsto-P$, and it is an automorphism.
\end{prop}
\begin{proof}
Formula (\ref{eq:areas}) is the Fourier transform of (\ref{eq:star}), and it is the product of the areas of \cite{CorNP} after the exchange of the two coordinates. By Theorem~1 of \cite{CorNP} it is the compact Okubo algebra and it composes. A rational number $n$ has $\res n{\bar\pi}3=\overline{\res n\pi3}$, hence $P(\bar\pi)=-P(\pi)$, and the reflection preserves the determinant.
\end{proof}

\subsection*{What the ordinary primes see.} A prime $p\equiv2$ modulo $3$ remains prime in $\Z[\omega]$. Every integer is a cube modulo $p$, since $p-1$ is not divisible by three, and its class is the origin. A prime $p\equiv1$ modulo $3$ is the product $\pi\bar\pi$ of two conjugate primes, which are two opposite points. Two opposite points different from the origin lie on one and only one line through the origin, and the four lines through the origin are the sets where $\chi_{(n)}=1$ for $n=2,3,6,12$. We have then an elementary fact on cubic residues that deserves to be stated on its own: \emph{for a prime $p\equiv1$ modulo $3$, either all the numbers $2$, $3$, $6$, $12$ are cubes modulo $p$, or exactly one of them is}. The five cases have density $\frac19$ and four times $\frac29$ among these primes. By the criteria of Gauss and Jacobi \cite{Cox}, $2$ is a cube if and only if $p=x^2+27y^2$, and $3$ is a cube if and only if $4p=x^2+243y^2$. Table~\ref{tab:primes} lists the first primes of each kind.

\begin{table}[h]
\centering\small
\begin{tabular}{ll}
\toprule
the cube among $2,3,6,12$ & primes $p\equiv1$ modulo $3$\\\midrule
all of them (the origin) & $307,\ 439,\ 499,\ 643,\ 727,\ 919,\ 997,\dots$\\
only $2$ & $31,\ 43,\ 109,\ 127,\ 157,\ 223,\ 229,\dots$\\
only $3$ & $61,\ 67,\ 73,\ 103,\ 151,\ 193,\ 271,\dots$\\
only $6$ & $7,\ 37,\ 139,\ 163,\ 181,\ 241,\ 313,\dots$\\
only $12$ & $13,\ 19,\ 79,\ 97,\ 199,\ 211,\ 331,\dots$\\
\bottomrule
\end{tabular}
\vspace{2mm}
\caption{\emph{The five classes of the ordinary primes. For instance $307=8^2+27\cdot3^2$ and $4\cdot307=16^2+243\cdot2^2$.}}\label{tab:primes}
\end{table}

The functions of the ordinary primes are the even functions on the square. By Proposition~\ref{prop:okubo} those with mean zero are a subalgebra of dimension four, which turns out to be quaternionic.

\begin{prop}\label{prop:tetra}
The even functions with mean zero are a para-quaternion algebra: there is a quaternionic product with unit $u$ and conjugation $x\mapsto\bar x$ such that $f\star g=\bar f\,\bar g$. If $\delta_0$ is the function of the class of the origin, the para-unit is
\begin{equation}\label{eq:paraunit}
u=\tfrac16\one-\tfrac32\,\delta_0 .
\end{equation}
The four functions $e_n$, with $n=2,3,6,12$, which are equal to $\frac23$ on the primes for which $n$ is a cube and to $-\frac13$ on the others, are idempotents, they are mutually orthogonal, and their sum is $-2u$. In particular their imaginary parts are the vertices of a regular tetrahedron.
\end{prop}
\begin{proof}
Let $\eta_n=\chi_{(n)}+\chi_{(n^2)}$ for $n=2,3,6,12$. The indicator of the line where $\chi_{(n)}=1$ is $\frac13(\one+\eta_n)$, hence $e_n=\frac13\eta_n$, and the four $e_n$ are a basis of the even functions with mean zero. Different notes that are not conjugate are orthogonal and $\ip{\chi_{(n)}}{\chi_{(n^2)}}=9$, so that $\ip{e_m}{e_n}$ is $2$ for $m=n$ and $0$ otherwise. By (\ref{eq:star}) $\eta_n\star\eta_n=3\eta_n$ and $e_n\star e_n=e_n$. For $m\neq n$ the four products of a note of $\eta_m$ with a note of $\eta_n$ have determinants $\pm[m,n]$, each twice, and only those with determinant $1$ survive, with coefficient $-3$; they are two conjugate notes. Therefore
\begin{equation}\label{eq:emen}
e_m\star e_n=-e_{mn}\ \ \text{if }[m,n]=1,\qquad e_m\star e_n=-e_{mn^2}\ \ \text{if }[m,n]=2,
\end{equation}
the index being read up to cubes and up to conjugation. For fixed $m$, when $n$ runs over the three other indices so does the index on the right-hand side of (\ref{eq:emen}), and the same holds for fixed $n$. Let $s=e_2+e_3+e_6+e_{12}$ and $u=-\frac12s$. Every point different from the origin is on one of the four lines and the origin is on all of them, so that $s=3\delta_0-\frac13\one$, which gives (\ref{eq:paraunit}). Moreover $\ip uu=2$, $\ip u{e_n}=-1$, and by (\ref{eq:emen}) $s\star e_n=e_n-(s-e_n)=2e_n-s$, i.e.,
\[
u\star e_n=-e_n-u=\ip u{e_n}\,u-e_n ,
\]
and in the same way for $e_n\star u$. By linearity $u\star f=f\star u=\ip uf\,u-f$ for all even $f$. Set $\bar f=\ip uf\,u-f$, which is an isometry of order two fixing $u$. The product $f\cdot g=\bar f\star\bar g$ has then unit $u$ and multiplicative norm, and a real algebra of dimension four with these properties and a positive norm is the algebra of quaternions. Finally, the $e_n$ have real part $-\frac12$, and four elements of norm one with this real part and vanishing scalar products have imaginary parts at mutual angles of cosine $-\frac13$.
\end{proof}

The ordinary primes therefore hear a quaternionic sound, in which the unit is the class of the primes where everything is a cube. Only the Eisenstein primes, which distinguish a point from its opposite, hear the whole Okubo algebra.

\subsection*{The lattice.} The Okubo algebra has an integral form on the $E_8$ lattice \cite{Cor26,CM26}, and in the present model this lattice has an arithmetic description. For $n\in\{2,3,6,12\}$ and $j\in\F_3$ consider the function
\begin{equation}\label{eq:enj}
e_{n,j}(\pi)=\begin{cases}\ \ \tfrac23&\text{if }\res n\pi3=\omega^j,\\[2pt]-\tfrac13&\text{otherwise,}\end{cases}
\end{equation}
which is the indicator of a cubic condition, minus its density. Let $\delta_P-\delta_Q$ be the difference of the indicators of two classes.

\begin{thm}\label{thm:lattice}
The integral combinations of the functions $\delta_P-\delta_Q$ and $e_{n,j}$ are a lattice of type $E_8$ for the scalar product $\ip fg=9\,\mathsf m(fg)$, where $\mathsf m$ is the mean value over the Eisenstein primes, and the lattice is closed under the product (\ref{eq:star}). Its nonzero idempotents are the twelve functions $e_{n,j}$. Two of them are orthogonal if they concern different numbers $n$, and have scalar product $-1$ if they concern the same number.
\end{thm}
\begin{proof}
The mean value over the primes of a class function is its mean value on the nine points by the theorem of Chebotarev, so that $\ip fg=\sum f(P)g(P)$. The sets where $\chi_{(n)}=\omega^j$ are the twelve lines of the affine plane $\F_3^2$, and the lattice generated by the differences of points and by the functions $\one_\ell-\frac13\one$, with $\ell$ a line, is the $E_8$ lattice of \cite{CorNP}, which is closed under the product (\ref{eq:areas}) and has the lines as its only nonzero idempotents. The exchange of the coordinates preserves this lattice. Two lines with different directions meet in one point, and two parallel lines do not meet.
\end{proof}

The $240$ roots are the $72$ differences of two classes and the $168$ functions which are, up to sign, the indicator of three classes minus one third. The twelve idempotents are grouped by the four cubic fields $\Q(\sqrt[3]n)$ in four triangles, which are mutually orthogonal lattices of type $A_2$. The norm of the algebra is a statement of density, and the product (\ref{eq:areas}) is a law of interaction between three primes, in which only the determinant of their classes matters.

\section{Fifth powers: the golden ratio and the Lie algebra \texorpdfstring{$E_8$}{E8}}\label{sec:five}
Let now $\ell=5$. The prime $p$ splits completely in $\Z[\zeta]$ when $p\equiv1$ modulo $5$, and a prime $\pi$ above it is the choice of a fifth root of unity $z$ modulo $p$; the golden ratio becomes the integer $1+z+z^4$, a root of $x^2-x-1$ modulo $p$. By Theorem~\ref{thm:arith} the classes are $125$, each with density $\frac1{125}$. The group that receives them is known to the theory of Lie groups. The simple complex Lie groups contain a few remarkable elementary abelian subgroups, called \emph{Jordan subgroups}, whose normaliser acts on them irreducibly and which grade the Lie algebra with no component at the identity. In the exceptional groups they were classified by Alekseevskii \cite{Al}, and they are
\begin{equation}\label{eq:jordan}
2^3\subset G_2,\qquad 3^3\subset F_4,\qquad 3^3\subset E_6,\qquad 2^5\subset E_8,\qquad 5^3\subset E_8,
\end{equation}
see \cite{El08,CLSS}. The first two are the groups of the dilations of the octonions and of the Albert algebra of the previous sections. For the last one we have the following.

\begin{thm}[Alekseevskii]\label{thm:E8}
The complex Lie algebra of type $E_8$ has a grading by the group $\Z_5^3$, unique up to automorphisms, in which the component of the identity is zero and each of the other $124$ components has dimension two. The normaliser of the grading group in $E_8$ is $5^3:SL_3(5)$, which acts on the components as the whole group of the linear maps of determinant one.
\end{thm}

We recall how the grading is constructed, since the count of the dimensions is elementary. Let $V$ and $W$ be two spaces of dimension five. By the maximal subgroup $(SL_5\times SL_5)/\Z_5$ the Lie algebra has a $\Z_5$-grading
\begin{equation}\label{eq:55}
\mathfrak e_8=\bigl(\mathfrak{sl}(V)\oplus\mathfrak{sl}(W)\bigr)\oplus(V\otimes\Lambda^2W)\oplus(\Lambda^2V\otimes\Lambda^4W)\oplus(\Lambda^3V\otimes W)\oplus(\Lambda^4V\otimes\Lambda^3W),
\end{equation}
of dimensions $48+4\cdot50=248$. Let $X$ be the cyclic shift of a basis and $Z$ the multiplication by the powers of $\zeta$. We let two generators act as $X$ and $Z$ on $V$ and as $X$ and $Z^2$ on $W$. Their commutator is a scalar $\eta$ on $V$ and $\eta^2$ on $W$, hence it is $\eta\cdot\eta^4=1$ on $V\otimes\Lambda^2W$, and the same happens in the other three pieces of dimension $50$. We obtain a commuting action of $\Z_5^2$ on (\ref{eq:55}). On $\mathfrak{sl}(V)$ and on $\mathfrak{sl}(W)$ each character different from the trivial one appears once. In a piece of dimension $50$ each of the $25$ characters appears twice: tensoring $V$ with a character does not change the class of the representation of the Heisenberg group on $V$, so that the multiplicity is the same for all the characters. Together with the $\Z_5$-grading (\ref{eq:55}) this gives a grading by $\Z_5^3$ with zero component at the identity and dimension two everywhere else.

The dictionary of the previous sections extends then to $E_8$ as it is. The components are labelled by the $124$ notes $\chi_a$ different from the constant, i.e., by the radicals $\sqrt[5]{\zeta^{a_1}\varphi^{a_2}5^{a_3}}$. The bracket of the component of $\sqrt[5]m$ with that of $\sqrt[5]n$ is contained in that of $\sqrt[5]{mn}$. A prime acts on each component by the scalar $\chi_a(\pi)$, and the $125$ classes of primes are the $125$ elements of the grading group. Since $248=2\cdot124$, the dimension of $E_8$ is twice the number of the notes that sound. The notes are grouped in $31$ quintic fields $K_5(\sqrt[5]n)$, the points of the projective plane of order five, and each field receives four components, a space of dimension eight, which is the rank of $E_8$. As for the Albert algebra, the symmetry $SL_3(5)$ makes the picture independent of the choice of the generators.

\subsection*{The golden ratio and Fibonacci.} Among the three questions the second is the most curious, and it has an elementary answer. Since $-1$ is a fifth power, $\varphi$ and its conjugate $-\varphi^{-1}$ have the same character up to inversion, so that the question whether the golden ratio is a fifth power modulo $p$ does not depend on the choice of the prime above $p$.

\begin{prop}\label{prop:fib}
Let $p\equiv1$ modulo $5$ be a prime and let $F_n$ be the Fibonacci numbers. The golden ratio is a fifth power modulo $p$ if and only if $p$ divides $F_{(p-1)/5}$.
\end{prop}
\begin{proof}
Let $n=(p-1)/5$, which is even, and let $\psi=-\varphi^{-1}$. Modulo a prime above $p$ the number $\sqrt5=\varphi-\psi$ is not zero, and $F_n=(\varphi^n-\psi^n)/\sqrt5$, hence $p$ divides $F_n$ if and only if $\varphi^n\equiv\psi^n=\varphi^{-n}$, i.e., $\varphi^{2n}\equiv1$. On the other hand $\varphi^n$ is a fifth root of unity, because $\varphi^{5n}=\varphi^{p-1}\equiv1$. A fifth root of unity with square one is one, and $\varphi^n\equiv1$ is the criterion of Euler for $\varphi$ to be a fifth power.
\end{proof}

The first primes of this kind are
\begin{equation}\label{eq:artiads}
211,\ 281,\ 421,\ 461,\ 521,\ 691,\ 881,\ 991,\ 1031,\ 1151,\ 1511,\ 1601,\ \dots
\end{equation}
which are the artiads of Lehmer \cite{Le}, and they are one fifth of the primes $p\equiv1$ modulo $5$. For instance $211$ divides $F_{42}=267914296=211\cdot1269736$. In the present language the artiads are the primes whose classes lie on the plane $x_2=0$ of $\F_5^3$, and by Theorem~\ref{thm:E8} this plane is not different from any other: there are $31$ planes through the origin, one for each quintic field. The first prime for which $\zeta$, $\varphi$ and $5$ are all fifth powers, i.e., the first prime in the class of the origin, is $13451$.

\section{Verification}\label{sec:ver}
The statements were tested with scripts in Python, available with their output as ancillary files. On the arithmetic side they compute the classes of the Eisenstein primes of norm $p<6\cdot10^4$, checking that the class is a function of the normalised prime modulo $18$ and that the correspondence with the $27$ residues is multiplicative. They examine all the ideals of $\Z[\omega]$ of norm at most $400$, finding those of Theorem~\ref{thm:moduli}. They compute the classes of the primes of $\Z[\zeta]$ above the primes $p<4\cdot10^5$, finding all the $125$ classes and confirming Proposition~\ref{prop:fib} on all the $8447$ rational primes, and with generators of $1500$ prime ideals they confirm that the classes correspond one to one to the residues modulo $(1-\zeta)^6$ up to units, while modulo $(1-\zeta)^5$ there are only $25$ residues with five classes each. The alternative on $2,3,6,12$ and the criteria of Gauss and Jacobi are confirmed for all the primes $p<10^5$ with $p\equiv1$ modulo $3$. On the algebraic side they build the Albert algebra from the cubic norm of the first construction of Tits, check the unit, the Jordan identity and $N(x^2)=N(x)^2$ on random elements, and compute the $729$ structure constants on the graded basis. They check the signs (\ref{eq:fano}), the product (\ref{eq:areas}) on all the $729$ triples of points, the closure of the roots of $E_8$ with the twelve idempotents, the relations (\ref{eq:emen}), and the characters of the four pieces of dimension $50$ in (\ref{eq:55}). The uniqueness of the grading and its normaliser in Theorem~\ref{thm:E8} are quoted from the literature.

\section{Conclusions and future developments}
In this work we asked a prime the same question three times: whether a root of unity and two more numbers are squares, cubes or fifth powers. We have seen that the answers are a point among $8$, $27$ and $125$, that the first two sets of classes carry the octonions and the Albert algebra as algebras of functions of the primes, and that the third is the group which cuts $E_8$ in $124$ planes. The Okubo algebra is the oriented half of the Albert product on each of the thirteen planes of cubic residues, and on one of them the $E_8$ lattice is made of the simplest statements on the cubic characters of $2$ and $3$. The moduli $24$, $18$ and $(1-\zeta)^6$, in which the answers are written, follow the same rule. It is quite surprising how the three primes $2$, $3$, $5$, which are the torsion primes of $E_8$ and the orders of the rotations of the icosahedron, appear here as exponents of residues.

We stress the limits of the result. The identification of the group of the classes with the grading group is canonical only up to the linear maps of determinant one, and it is the symmetry of the Jordan subgroups that makes this harmless. We do not have an arithmetic reason that would select the exceptional algebras, beyond the count of the generators. For $E_8$ we have not written the bracket on the notes, as we did for the two algebras in (\ref{eq:f}) and (\ref{eq:albert}). Such a formula would give a model of $E_8$ as an algebra of pairs of functions on the primes of $\Z[\zeta]$, and it would be interesting to know whether the golden ratio enters its structure constants. The subgroup $2^5$ of (\ref{eq:jordan}) suggests to ask a rational prime about five numbers instead of three. Finally, the sum of the integers, from which the request of covariance was taken, is still outside the picture.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}